\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{
 pdftitle={Noncomputable sum capacity of a deterministic Z-interference channel},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={Z-interference channel, zero-error capacity, computability, finite actions, OpenAI Codex},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -.6ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.4ex plus -.4ex minus -.2ex}{.9ex plus .2ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{\color{coal}#1.}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\X}{\mathcal X}
\newcommand{\bad}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\capa}{C_{\Sigma}}
\newcommand{\zero}{C_{\Sigma,0}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Noncomputable sum capacity of a\\
deterministic Z-interference channel\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
The sum capacities of finite deterministic memoryless Z-interference
channels realize exactly the computably enumerable Turing degrees.
Only the second receiver sees interference. For each degree our
construction gives a single channel on which the same sum
is optimal for zero error, vanishing maximal error and vanishing average
error. It is approached by zero-error codes in which the first sender
uses its entire output alphabet at every position, with each message
delivered verbatim. In particular the best second rate at this full
first rate can have the degree of the halting problem. The proof recovers
permutations from arbitrary block codes with the expected number of
errors bounded linearly by an entropy loss.\par
\endgroup

\section{One channel and one real number}

A deterministic Z-interference channel has outputs $O_1=f(a)$ and
$O_2=g(a,b)$ for inputs $a,b$ in finite alphabets. At length $n$ the
same pair of functions is applied separately in each coordinate. The
senders encode independent uniform messages without feedback. Each
receiver decodes its own message from its own output. Rates are in bits
per use, and all logarithms are to base two. Write $\capa$ for the
supremum of sums of achievable rates with vanishing average probability
of any decoding error, and $\zero$ for its zero-error analogue. We
take closures of achievable rate pairs.

\begin{theorem}\label{thm:main}
There is a fixed finite deterministic Z-interference channel for which
\[
       \zero=\capa,\qquad \deg_T(\capa)=\mathbf 0'.
\]
The same sum is obtained with vanishing maximal error. If
$C_1=\log|\im f|$, the point $(C_1,\capa-C_1)$ belongs to the zero-error
region. The first message can range over $(\im f)^n$ and be delivered
unchanged. More generally, for each computably enumerable set $D$
one can replace $\mathbf 0'$ above by $\deg_T D$, choosing a separate
channel for each $D$.
\end{theorem}

An oracle for a real here supplies rational approximations to any
requested accuracy. For the first channel, such approximations decide
halting, and a halting oracle supplies them. The theorem asserts existence.
The alphabet sizes can be very large.

The preprint of 15 December 2026 \cite[Theorems~1.1 and 2.1,
\S6.1]{two} already constructs a single deterministic interference
channel of halting degree under all three criteria and a single local
score of that degree on finite actions. Both of its outputs depend on
both inputs. Here interference is one-sided, the full first rate is
compatible with the optimal sum, and the degree can be prescribed.

Even on deterministic Z-interference channels, no algorithm estimates
the sum capacity to within one bit uniformly over channel tables
\cite[\S5.5]{multi}, \cite[\S4.4]{peng}. We use overlapping tables
of word images as in Peng \cite[\S2.3]{peng} and Xiao
\cite[p.~5]{xiao}. To determine the degree for a \emph{single}
channel, our converse must lose no fixed positive amount per use.

\medskip
\noindent{\footnotesize\color{slate}\textit{Provenance.}
Developed and written with OpenAI Codex under Mack Grenfell's direction.
There has been no human mathematical review or peer review.\par}

\subsection{How the two reductions fit together}
We first specify the finite object to be encoded. Fix $d\ge1$ generators,
a finite label alphabet with a distinguished reward bit, and a finite
list of tests. An assignment on $[n]=\{1,\ldots,n\}$ consists of
permutations $\pi_1,\ldots,\pi_d$ and a label at every point. Words
use generators and their inverses. Products act from right to left,
so $(wg)i=w(\pi_g i)$. A test at $i$ may read the labels at finitely
many $wi$. It may require a Boolean condition on those labels or, when
such a condition holds, require $ui=vi$. Let $L\ge1$ bound the reduced
word lengths. A point fails if any test there fails.

\begin{proposition}[Finite tests]\label{prop:tests}
For every computably enumerable set $D$ there are fixed tests of this
form, a constant $c<\infty$ and $r\in[0,1]$ of degree $\deg_T D$ such
that every finite assignment satisfies
\begin{equation}\label{eq:local}
    \#\{\text{rewarded points}\}\le nr+c\,\#\{\text{failed points}\}.
\end{equation}
Along a sequence of finite assignments the failure fraction tends to
zero and the reward fraction tends to $r$.
\end{proposition}

\begin{theorem}[From tests to a channel]\label{thm:transfer}
Given any fixed tests satisfying \eqref{eq:local} with the stated
approximating assignments, there is a finite deterministic Z-interference
channel with
\begin{equation}\label{eq:value}
      \zero=\capa=Q+\lambda r
\end{equation}
for computable constants $Q$ and $\lambda>0$. Its first receiver can
operate at full rate as in Theorem~\ref{thm:main}.
\end{theorem}

We prove Theorem~\ref{thm:transfer} first. In the code attaining the
bound, a permutation makes one observed field vector a copy of the
interference on another vector. A converse must recover this
permutation even though a single encoder supplies \emph{all} the field
vectors. Sections~\ref{sec:five}--\ref{sec:match} do this using conditional
laws, the entropic inverse theorem of Gowers, Green, Manners and Tao
\cite{ggmt}, and a rank estimate. Section~\ref{sec:loss} accounts for
the remaining symbols of the deterministic channel.

Sections~\ref{sec:gap}--\ref{sec:count} prove Proposition~\ref{prop:tests}.
The finite-action gap comes from the subgroup tests of Bowen, Chapman,
Lubotzky and Vidick \cite{bclv} and the tailored games of Bowen,
Chapman and Vidick \cite{bcv}. We give a second route to that gap in
Appendix~\ref{app:gap}. The proof of the proposition charges erroneous
rewards to local failures by delaying the reward for each computation.
The program issuing the tests needs no numerical bound on the constants
in \eqref{eq:local} or in the channel converse.

\section{The channel}\label{sec:channel}
Fix the tests in Theorem~\ref{thm:transfer}. All constants implicit
in $O(\cdot)$ in the channel proof may depend on these tests and the
field chosen below. They are independent of the block length, the
input laws and the integer $M$ used for the reward.

\subsection{Tables and their two readings}
We use a shifted table comparison
\cite[\S2.3]{peng}, \cite[p.~5]{xiao}.
A table $\tau_i$ at time $i$ has an entry for each reduced word of
length at most $L+1$. An entry consists of a label and two lists of $d$
tags from an alphabet of eight letters, identified with three-bit
strings. Write $t^+_{g,i},t^-_{g,i}$ for the two tags of index $g$ at
the empty word. Let $t$ be the vector of all these centre tags in a
block. There are $m=dn$ slots $(g,i)$ and $2m$ centre tags.

At each slot form two symbols of a common finite alphabet $\A$,
\begin{equation}\label{eq:cat}
 a_{g,i}=\big(g,(\tau_i(w))_{|w|\le L}\big),\qquad
 b_{g,i}=\big(g,(\tau_i(wg))_{|w|\le L}\big).
\end{equation}
In the second expression reduce the word after appending $g$. The
first symbol reveals $t^+_{g,i}$ at the empty index. The second reveals
$t^-_{g,i}$ at index $g^{-1}$. These are two fixed reading functions
on $\A$, each defined on the entire alphabet.

A time is \emph{bad} if the label supplied there by sender one
disagrees with the centre label of sender two's table, or if the table
fails a local test. Call the other times good. In testing a table use the recorded labels and
replace each required equality of points by equality of their two
lists of tags. The centre label determines the reward bit even at bad times.

\subsection{A choice of field}
We use scalars for the symbols in \eqref{eq:cat}. The reason for
requiring five distinct values will appear in Section~\ref{sec:five}.

\begin{lemma}\label{lem:field}
There are a prime $p>|\A|$ and an injection $\sigma:\A\to\F^\times$
with the following property. For any ordered five distinct values
$z_0,\ldots,z_4$ in the image, the pair
\[
 \left(\frac{(z_2-z_1)(z_j-z_0)}
              {(z_2-z_0)(z_j-z_1)}\right)_{j=3,4}
\]
determines the entire ordered five-tuple.
\end{lemma}
\begin{proof}
Give each letter its own indeterminate over the rationals. Each
component depends nontrivially on exactly its four variables, as is
seen by varying one with the other three fixed. Equality of both
rational functions for two tuples thus identifies the common set of
three variables and the fourth and fifth individually. As a function
of $z_3$, the first component takes $z_0,z_1,z_2$ to $0,\infty,1$,
respectively. This determines their order.

For each pair of different tuples take the numerator of one nonzero
component difference after clearing denominators. Multiply all these
nonzero polynomials, the indeterminates and their pairwise differences.
The product has a nonzero integer evaluation, by induction on the
number of variables. Reduce that evaluation modulo a sufficiently
large prime avoiding its prime divisors. This also gives a finite
search for the desired scalars.
\end{proof}

\subsection{Inputs and outputs}
Fix $M\ge2$, let $G=\Z/(M(M+1))\Z$, and set $b_0=16$. We describe the
product channel at length $n$ to make the array notation explicit.
At any one use the inputs are unrestricted tuples of the following
symbols.
\begin{itemize}
\item Sender one has a label and four field vectors
$X,U,V,Y\in\F^d$. It also supplies the tuple $W_i=(h_i,w_{i,1},\ldots,w_{i,b_0})\in\{0,1\}\times G^{b_0}$.
\item Sender two supplies the table, a selector $s_i\in[b_0]$, and
payloads $P_i\in\F^d$, $P_{h,i}\in\Z/3\Z$, $P_{w,i}\in G$.
\end{itemize}
Write $T$ for the entire second input block. We use the same letters
for the vectors concatenated over the block, and $s,W$ for the words
of selectors and supplementary symbols. Put
\[
 D_a=\diag(\sigma(a_{g,i})),\quad D_b=\diag(\sigma(b_{g,i})),\quad
 D(T)=\diag(D_a,D_b).
\]
With $A=(X,U)$, $B=(V,Y)$ define
\begin{equation}\label{eq:mixture}
 Z=(Z_a,Z_b)=A+D(T)B=(X+D_aV,\ U+D_bY).
\end{equation}
The additional interference $C=(C_h,C_w)$ is given by
\[
 C_{h,i}=\begin{cases}2&\text{at a good time},\\ h_i&\text{at a bad time},\end{cases}
 \qquad
 C_{w,i}=\begin{cases}(M+1)w_{i,s_i}&\text{at a reward},\\
                       M w_{i,s_i}&\text{otherwise}.\end{cases}
\]
The two outputs are
\begin{equation}\label{eq:outputs}
 O_1=(X,V,W),\qquad
 O_2=(t,s,Z_b,\ P+Z_a,\ P_h+C_h,\ P_w+C_w).
\end{equation}
Every operation acts within one use. A word in \eqref{eq:cat} is an
index into a single input symbol. No permutation is supplied to the
channel. In particular \eqref{eq:outputs} defines one deterministic
memoryless rule.

Set
\begin{align}
 C_1&=2d\log p+1+b_0\log|G|,\qquad \lambda=\log((M+1)/M),\nonumber\\
 Q&=C_1+d\log p+2d\log8+\log b_0+\log3+\log M .
 \label{eq:Q}
\end{align}
The choice of $M$ will be made once in Section~\ref{sec:loss}.

\subsection{A zero-error code}
Given a finite assignment, let $(\Pi x)_{g,i}=x_{g,\pi_g i}$.
Use the assigned labels at sender one. Send all $X,V,W$ freely, setting
$U=\Pi X$ and $Y=\Pi V$. Sender two may choose every centre tag and
selector freely. Fill $\tau_i(w)$ with the label and tags at $wi$.
Then $b_{g,i}=a_{g,\pi_g i}$, so $\Pi D_a=D_b\Pi$. In particular
$Z_b=\Pi Z_a$. The second decoder knows $\Pi$ from the code and
recovers $P$ by subtraction.

At every point passing the original tests, the added ternary value is
two for every tag word. Send all ternary symbols on those points and
a fixed one on the others. The cyclic interference lies in the subgroup
of order $M$ at a reward and of order $M+1$ otherwise. Use one
representative of each coset as payload. The receiver knows the reward
locations, so this sends $M+1$ or $M$ symbols respectively without
error, for every $W$ and $s$.

With $u$ failures and $v$ rewards the log product of message sizes is
$nQ+\lambda v-u\log3$. This proves the lower bound in \eqref{eq:value}
in closure. Repeating any such code and using an arbitrary short
remainder for the first message alone gives the same limiting rates
at all sufficiently large lengths, with every first output word
still available.

\section{Recovering structure from five mixtures}\label{sec:five}

We now work with \emph{any} independent input blocks of the two
senders. There are no independence assumptions within a block. Let
$E,F$ be the expected numbers of bad and rewarded times. Put
$\ell=m\log p$ and define the losses
\begin{align}
 D_t&=2m\log8-H(t),\qquad K=\ell-H(Z_b\mid t),\nonumber\\
 J&=\ell-H(X,V)+H(Z\mid T),\qquad \Delta=D_t+J+K+E.
 \label{eq:arrayloss}
\end{align}
They are nonnegative. Indeed, for fixed $T=u$, the first half of
\eqref{eq:mixture} is a linear map of $(X,V)$ with fibres of size $p^m$.
The law of the first input is unchanged on fixing $u$.

\begin{proposition}[Array estimate]\label{prop:arrays}
Under \eqref{eq:local} every such pair of input laws satisfies
\begin{equation}\label{eq:goal}
                 F\le nr+O(\Delta).
\end{equation}
The estimate uses no restriction on the extra coordinates of either
sender.
\end{proposition}

The proof occupies this section and Section~\ref{sec:match}. We start
by selecting five fixed diagonal matrices. Their observations of the
same first input can be highly dependent.

\subsection{A coupling using the visible tags}
\begin{lemma}\label{lem:couple}
There is a coupling of five copies $u_0,\ldots,u_4$ of $T$ for which
the expected number of the $2m$ slots with a repeated diagonal value
among the $D(u_j)$ is $O(D_t)$.
\end{lemma}
\begin{proof}
Expose the $2m$ centre letters in a fixed order, using at each step
the five conditional distributions given the respective pasts.
When all their atoms are at most $1/5$, the five rows form a
$5\times8$ matrix with row sums one and column sums at most one.
Add three rows by sharing each column deficit equally. This doubly
stochastic matrix is a convex combination of permutation matrices.
Indeed the positive entries support a perfect matching since any
set of rows has at least as many neighbours, by the row and column
sums. Subtract the smallest weight along a perfect matching and
renormalize the remainder, iterating until it vanishes. Sampling
this decomposition couples the five letters to be distinct.

At any other step couple arbitrarily. A law with largest atom at least
$1/5$ has entropy bounded strictly below $\log8$ by compactness and
uniqueness of the uniform maximizer. The chain rule, summed over the
five marginals, bounds the expected number of these steps by $O(D_t)$.
Complete each input using its law given its own centre tags. Distinct
letters force distinct scalars at the corresponding slot by the two
readings following \eqref{eq:cat}.
\end{proof}

For $u$ fixed, put $h(u)=H(A+D(u)B)$, using the first sender's law.
At a first-half slot the two mixtures from the first two draws of
Lemma~\ref{lem:couple} give two linear equations for the entries
of $(X,V)$. Their determinant is the difference of the scalars.
At a repeated slot one extra field symbol suffices. Here we fix the draws, bound the
entropy and then average. Thus
\[
 H(X,V)\le 2\E h(T)+O(D_t),\qquad
 2\ell-H(X,V)\le 2J+O(D_t).
\]
Fix a realization of the five draws for which the number of repeated
slots plus the sum of the five nonnegative quantities
$\ell-H(X,V)+h(u_j)$ is at most its expectation. At each repeated
slot change the five values to any five distinct alphabet values.
Only $O(\Delta)$ slots change. Two observations equal outside $a$
slots differ in entropy by at most $a\log p$. We obtain fixed
diagonals $D_0,\ldots,D_4$ with all pairwise differences invertible,
and, writing $Z^{(j)}=A+D_j B$,
\begin{equation}\label{eq:five}
 H(Z^{(j)})=\ell+O(\Delta),\qquad H(X,V)\ge2\ell-O(\Delta).
\end{equation}
These diagonals need no longer be generated by valid tables.

\subsection{Conditional linear graphs}
Write $v=(v^+,v^-)$ for the two $m$-coordinate blocks of a vector
in $\F^{2m}$. Use the analogous superscripts for diagonal matrices.
Define two rescaled observations
\[
 S=(D_2-D_1)(D_0-D_1)^{-1}Z^{(0)},\qquad
 R=(D_2-D_0)(D_1-D_0)^{-1}Z^{(1)}.
\]
Then $S+R=Z^{(2)}$. Any two of $S,R,S+R$ determine
$\X=(A,B)$, and $(S^+,R^+)$ is an invertible linear image of $(X,V)$.
Consequently each of the three entropies is $\ell+O(\Delta)$ and all
three pairwise mutual informations are $O(\Delta)$.

\begin{lemma}\label{lem:graphs}
One can extend the first sender's probability space by a finite random
variable $\xi$, independently of the second sender, with
$I(\xi;\X)=O(\Delta)$. There are $m\times m$ matrices $N_\xi$ over
$\F$ such that
\begin{align}
 H(S^+,R^+\mid\xi)&\ge 2\ell-O(\Delta),\label{eq:pluses}\\
 H(S^- -N_\xi S^+,R^- -N_\xi R^+\mid\xi)&=O(\Delta).
 \label{eq:graphs}
\end{align}
\end{lemma}

\begin{proof}
For laws $P,Q$ on an abelian group use the entropic Ruzsa distance
\[
 d(P,Q)=H(P'-Q')-\tfrac12 H(P')-\tfrac12 H(Q'),
\]
where $P',Q'$ are independent with the indicated laws. We include
the conditional estimate from \cite[Proposition~A.1(i),(iii) and
(5.20)]{ggmt} to distinguish the two uses of independence below.
For any jointly distributed $L_1,L_2,L_3$ with sum zero,
\begin{equation}\label{eq:bsg}
 \E_z d(\mathcal L(L_1\mid L_3=z),\mathcal L(L_2\mid L_3=z))
       \le \sum_{a<b} I(L_a;L_b).
\end{equation}
To see this, set $Z_*=L_1+L_2$ and draw two conditionally
independent copies $(A_i,B_i)$ of $(L_1,L_2)$ given $Z_*$.
Then $A_1-B_2=A_2-B_1$ is a function of each of the pairs
$(A_1,B_2)$ and $(A_2,B_1)$. Its entropy is at most their mutual
information. The four variables together have entropy
$2H(L_1,L_2)-H(Z_*)$, since they determine the sum. Thus
\[
 H(A_1-B_2\mid Z_*)\le 2H(L_1)+2H(L_2)-2H(L_1,L_2)+H(Z_*).
\]
Subtract $H(L_1,L_2)-H(Z_*)$, which equals both
$H(L_1\mid Z_*)$ and $H(L_2\mid Z_*)$. This gives \eqref{eq:bsg}
since all three pairs of the $L_i$ have the same entropy.

For independent $U',V',W'$, the pair $(U'-V',V'-W')$ determines
$U'-W'$ and, given $U',W'$, still has entropy $H(V')$. Consequently
$H(U'-W')+H(V')\le H(U'-V')+H(V'-W')$, proving the triangle
inequality for $d$. Hence the mean self-distance of the first
conditional law in \eqref{eq:bsg} is at most twice its right side.

The entropic inverse theorem \cite[Theorem~1.3]{ggmt} in a group
of exponent $p$ gives, for any law $P$, a subgroup $H_0$
with $d(P,U_{H_0})\le C_p d(P,P)$, where $U_{H_0}$ is uniform on
$H_0$. The constant is independent of the dimension. In the prime
field here every additive subgroup is a linear subspace.

Use \eqref{eq:bsg} for $(S,-S-R,R)$ and apply the inverse theorem
separately to $P_y=\mathcal L(S\mid R=y)$. Obtain subspaces $H_y$
with $\E_y d(P_y,U_{H_y})=O(\Delta)$. For a vector $L$ of law $P$,
\[
 2d(P,U_{H_0})=H(L\bmod H_0)
      +\big(\log|H_0|+H(L\bmod H_0)-H(L)\big).
\]
Both terms are nonnegative by the coset size bound. In particular
the mean quotient entropy is $O(\Delta)$ and
$\E_y\dim H_y\log p=\ell+O(\Delta)$, since
$H(S\mid R)=\ell+O(\Delta)$.

Let $\mathrm{pr}$ project onto the first $m$ coordinates. We have
$H(S^+\mid R)\ge H(S^+,R^+)-\ell-I(S;R)\ge\ell-O(\Delta)$ by
\eqref{eq:five}. In each conditional law the entropy of $S^+$ is at most the
quotient entropy plus $\dim(\mathrm{pr}\,H_y)\log p$. Thus both the
mean codimension of $\mathrm{pr}\,H_y$ and the mean dimension of the
projection kernel in $H_y$ are $O(\Delta)$. Choose a complement of
this kernel in $H_y$ and extend its graph to the graph of a map
$N_y^{S}:\F^m\to\F^m$. The image of $H_y$ under
$v\mapsto v^- -N_y^S v^+$ has dimension at most the kernel dimension.
Conditioning on the coset now gives
\[
       \E_y H(S^- -N_y^S S^+\mid R=y)=O(\Delta).
\]
Exchanging $S,R$ gives maps $N_x^R$ with the analogous estimate
conditional on $S=x$.

Given $(S,R)$, draw $y$ from $\mathcal L(R\mid S)$ and $x$ from
$\mathcal L(S\mid R)$, independently of one another given $(S,R)$.
Take $\xi=(y,x)$. By subadditivity and this conditional independence,
\[
 I(\xi;\X)=I(\xi;S,R)
   \le I(y;S,R)+I(x;S,R)=2I(S;R).
\]
This proves \eqref{eq:pluses}. The pairs $(S,y)$ and $(x,R)$ both
have law $\mathcal L(S,R)$. Further conditioning on the other
draw shows that
\[
 H(S^- -N_y^S S^+,R^- -N_x^R R^+\mid\xi)=O(\Delta).
\]
In particular the two different conditional subspaces have been
obtained without replacing the actual observations by independent
ones.

We record the linear estimate used to identify the maps. Conditional
on $\xi$, let $V_0$ have $2m$ coordinates with
$H(V_0\mid\xi)\ge2\ell-O(\Delta)$. For a linear map $L_\xi$ and
a vector $e$ with $H(e\mid\xi)=O(\Delta)$,
\begin{equation}\label{eq:rankentropy}
 H(L_\xi V_0+e\mid\xi)\ge \E_\xi\rk(L_\xi)\log p-O(\Delta).
\end{equation}
Indeed a fibre has size $p^{2m-\rk(L_\xi)}$, and one can recover
$L_\xi V_0$ from the sum and $e$. No independence of the error is
required. The same proof for any number of output coordinates gives
$H(L_\xi V_0\mid\xi)\le\E_\xi\rk(L_\xi)\log p$.

Apply \eqref{eq:rankentropy} to $(S^+,R^+)$ and the map
$(v,w)\mapsto(v+w,N_y^Sv+N_x^Rw)$. Its rank is
$m+\rk(N_y^S-N_x^R)$. Since $H(S+R)\le\ell+O(\Delta)$, the mean
rank of the difference is $O(\Delta)$. Set $N_\xi=N_y^S$ and replace
$N_x^R$ by $N_\xi$ in the second error. This costs at most the mean
rank of the difference times $\log p$, proving \eqref{eq:graphs}.
\end{proof}

\subsection{Which diagonals preserve the graph?}
For a diagonal $D$ of size $2m$ and $N=N_\xi$ write
\[
       \rho_N(D)=\rk(ND^+-D^-N).
\]
The quantity is subadditive under sums and products. For products use
\[
 N(D_1D_2)^+-(D_1D_2)^-N
  =(ND_1^+-D_1^-N)D_2^++D_1^-(ND_2^+-D_2^-N).
\]
Also $\rho_N(D^{-1})=\rho_N(D)$ for invertible $D$, by multiplication
on both sides by the block inverses. Scalars times the identity have
zero cost.

\begin{lemma}\label{lem:commute}
For a fresh input $T$ independent of $(\X,\xi)$,
\begin{equation}\label{eq:commute}
             \E_{\xi,T}\rho_{N_\xi}(D(T))=O(\Delta).
\end{equation}
\end{lemma}
\begin{proof}
For $j=3,4$ write
\[
 Z^{(j)}=L_j S+R_j R,\qquad
 L_j=(D_j-D_1)(D_2-D_1)^{-1},\quad
 R_j=(D_j-D_0)(D_2-D_0)^{-1}.
\]
This follows by taking coefficients of $A,B$. Both diagonals are
invertible. Set $G_j=L_j^{-1}R_j$. The vector $L_j^{-1}Z^{(j)}$
equals $S+G_jR$. Up to an error of conditional entropy $O(\Delta)$
by \eqref{eq:graphs}, this is the image of $(S^+,R^+)$ under
\[
       (v,w)\longmapsto(v+G_j^+w,\ Nv+G_j^-Nw).
\]
Subtracting $N$ times the first output from the second gives rank
$m+\rho_N(G_j)$. Since $H(S+G_jR)=H(Z^{(j)})$, equations \eqref{eq:five},
\eqref{eq:pluses} and \eqref{eq:rankentropy} give $\E_\xi\rho_N(G_j)=O(\Delta)$.

The two entries of $G_3,G_4$ at any slot are exactly the pair of
Lemma~\ref{lem:field}. Each $D_i$, $0\le i\le 2$, is therefore a fixed
polynomial in these two diagonals, independent of $m$. Indeed extend
each decoding function arbitrarily to $\F^2$ and interpolate using
$1-(x-z)^{p-1}$ as the indicator of $x=z$. Subadditivity now gives
$\E_\xi\rho_N(D_i)=O(\Delta)$. The same bound holds for each diagonal coefficient in the inverse
change of variables
\begin{align*}
 B&=(D_2-D_1)^{-1}S+(D_2-D_0)^{-1}R,\\
 A&=-D_1(D_2-D_1)^{-1}S-D_0(D_2-D_0)^{-1}R .
\end{align*}
For any such coefficient $D$,
\[
 (DS)^- -N(DS)^+= D^-(S^--NS^+)+(D^-N-ND^+)S^+ .
\]
The first term has conditional entropy $O(\Delta)$ by \eqref{eq:graphs}
and the second by its mean rank. Applying the identity also to $R$ proves
\begin{equation}\label{eq:UV}
            H(U-NX,Y-NV\mid\xi)=O(\Delta).
\end{equation}

Finally, condition on $(\xi,T)$ and use the map
$(v,w)\mapsto(v+D_aw,Nv+D_bNw)$ of rank $m+\rho_N(D(T))$.
The entropy of $(X,V)$ under this conditioning averages at least
$2\ell-O(\Delta)$ by independence and Lemma~\ref{lem:graphs}.
The error in \eqref{eq:mixture} has conditional entropy $O(\Delta)$
by \eqref{eq:UV}. Thus \eqref{eq:rankentropy} gives the claimed bound
since $H(Z\mid \xi,T)\le H(Z\mid T)\le\ell+J$.
\end{proof}

\section{Recovering permutations}\label{sec:match}

The matrices $N_\xi$ may be singular. We first recover a matching on
a largest nonsingular minor and then use the visible $Z_b$ to bound
the unmatched part. The choices of minor and matching will depend on
$\xi$ and the laws alone. In particular they will not depend on the
fresh table realization.

For every fixed function $\varphi:\A\to\F$ we have
\begin{equation}\label{eq:phi}
 \E_{\xi,T}\rk\big(N\diag(\varphi(a))-\diag(\varphi(b))N\big)
              =O(\Delta).
\end{equation}
Here $a,b$ denote the lists in \eqref{eq:cat}. This follows by
interpolating $\varphi$ as a polynomial in $\sigma$ and using the
product rule above. Every set of $k$ distinct bits of the visible tags
has entropy at least $k-D_t$, by bounding the entropy of all remaining
bits by their count. The same statement holds for any fixed $\xi$ and
a set chosen using $\xi$, since $T$ is independent of $\xi$.

\subsection{An invertible minor}
\begin{lemma}\label{lem:monomial}
Let $P$ be an invertible $k\times k$ matrix over a field. Let $u,v$
be random bit vectors of length $k$, with arbitrary joint law and
$H(u)\ge k-\eta$. There is a monomial matrix $P_0$ (one nonzero per
row and column) with
\[
 \rk(P-P_0)\le 12\eta+
       24\,\E\rk\big(P\diag(u)-\diag(v)P\big).
\]
\end{lemma}
\begin{proof}
Choose a maximum number $s$ of rows $R_0$ on which two disjoint sets
of columns $L_0,L_1$ each form a basis. Empty sets are allowed.
The block $(P^{-1})_{L_0,\overline{R_0}}$ has row rank $s$.
Indeed a row combination vanishing on $\overline{R_0}$ would give a
row supported on $R_0$ whose product with $P$ is supported on $L_0$.
Restriction to $L_1$ forces that row, and hence the combination, to
vanish.

Condition on $u_{\overline{L_0}}$ and take two independent samples
of the remaining bits. In the block $R_0,\overline{R_0}$ the difference
of the resulting conjugates $P\diag(u)P^{-1}$ is
\[
 P_{R_0,L_0}\diag(u_{L_0}-u'_{L_0})(P^{-1})_{L_0,\overline{R_0}}.
\]
Its rank is their Hamming distance. Each block has rank bounded by
the rank in the statement, since $\diag(v)$ is zero there. One may
complete each sample with its conditional $v$. For a bit of conditional
probability $a$ the disagreement chance is
$2a(1-a)\ge 1/2-(1-h_2(a))$, where $h_2$ is binary entropy. Indeed
$1-h_2(a)\ge 2(a-1/2)^2$ by the second derivative bound.
As $H(u_{L_0}\mid u_{\overline{L_0}})\ge s-\eta$, conditional
subadditivity gives
\[
           s/2-\eta\le 2\E\rk(P\diag(u)-\diag(v)P).
\]

It remains to approximate $P$ within rank $6s$. Eliminate the entries
below the basis on $R_0,L_i$ by subtracting combinations of the pivot
rows, separately for $i=0,1$. In each result restrict to rows outside
$R_0$ and columns outside $L_0\cup L_1$. The two remaining matrices
have $k-s$ rows and full column rank $k-2s$, since the full Schur
complement for either basis is invertible. In a row nonzero in both,
the two supports must be the same singleton. Otherwise we could
choose distinct nonzero columns, one for each elimination, and append
this row and the respective columns to the two bases, contradicting
maximality.

Each remaining matrix has at most $s$ zero rows. Discarding from
the first matrix all rows zero in the second leaves rank at least
$k-3s$. Thus there are at least $k-3s$ distinct columns
supporting singleton rows common to the two eliminations. Keep one
such row per column. Match them using the entries from the first
elimination, and extend to a monomial matrix arbitrarily. The first
elimination subtracts a matrix of rank at most $s$. The difference from the
monomial matrix after elimination is supported on the $2s$ deleted
columns and at most $3s$ unmatched rows. This proves the estimate,
including $k=0$.
\end{proof}

For each $\xi$ take row and column sets $I,J_0$ of a nonsingular
minor $P=N_{I,J_0}$ of size $k=\rk N$. Apply \eqref{eq:phi} with
$\varphi$ the first bit of the positive tag of index $g$ at the empty
index of a catalogue symbol. Its source bits on $J_0$ have deficit at
most $D_t$. Restrict the difference to the minor and use
Lemma~\ref{lem:monomial}. We obtain $P_0$ with
$\E_\xi\rk(P-P_0)=O(\Delta)$. In \eqref{eq:commute} restricted to
the minor we may thus substitute $P_0$ at twice this rank cost. Since
$\sigma$ is injective, the new rank counts precisely the disagreements
for the matching $\pi:I\to J_0$ defined by the nonzeros of $P_0$.
Thus
\begin{equation}\label{eq:match}
      \E_{\xi,T}\#\{i\in I:b_i\ne a_{\pi(i)}\}=O(\Delta),
\end{equation}
where $i$ here indexes a slot. This compares whole catalogue symbols.

\subsection{Rows outside the minor}
\begin{lemma}\label{lem:rows}
The mean rank of $N_{\bar I,*}$ is $O(\Delta)$, and
$\E_\xi(m-k)=O(\Delta)$.
\end{lemma}
\begin{proof}
Use \eqref{eq:phi} with the function reading the first bit of the
negative tag of index $g$ at word $g^{-1}$. On $b_i$ this reads a
visible centre bit. Restrict to rows $\bar I$ and columns $J_0$.
By \eqref{eq:match} we may replace each column bit at $j$ by the
visible bit at $\pi^{-1}(j)$, at an expected cost $O(\Delta)$ in
rank because each change affects only one column. The row and column
bits are now \emph{disjoint} sets of visible bits.

Take a nonsingular submatrix $P'$ of size $h=\rk N_{\bar I,J_0}$ in
this rectangle, chosen before the bits. The $2h$ corresponding bits
have deficit at most $D_t$. In the resulting difference
$P'\diag(u)-\diag(v)P'$ consider the rows with $v_i=0$ and columns
with $u_j=1$. There the entries are those of $P'$. For independent
fair bits the expected rank of this submatrix is at least $h/4$.
Indeed the chosen columns are independent, and conditional on them
a row basis retains half its members in expectation.

Couple the actual bits to independent fair ones successively. Given
the actual past, use a fresh uniform number for both the conditional
bit with probability $a$ and the fair bit, giving mismatch probability
$|a-1/2|$. By the binary entropy bound above, Cauchy--Schwarz and
the chain rule, the expected number of mismatches is at most
$\sqrt{hD_t}$. Each change adds or removes at most one row or column.
The conditional expected rank is therefore at least
\[
        h/4-\sqrt{hD_t}\ \ge\ h/8-2D_t .
\]
Averaging gives $\E_\xi h=O(\Delta)$. Since $J_0$ spans the entire
column space of $N$, restriction to $\bar I$ preserves this spanning
property. This proves the first assertion.

For the second, \eqref{eq:UV} and the first assertion imply
\[
             H(U_{\bar I},Y_{\bar I}\mid\xi)=O(\Delta).
\]
All restrictions here are made in the conditional law for $\xi$.
Independence of $T$ from $(\X,\xi)$ gives
$I(\xi;Z_b\mid t)\le I(\xi;\X,T\mid t)=I(\xi;\X)$.
Using $K$ from \eqref{eq:arrayloss} we conclude that
\begin{align*}
 \ell-O(\Delta)&\le H(Z_b\mid t,\xi)\\
 &\le \E_\xi\big[k\log p+(m-k)\log|\A|\big]+O(\Delta).
\end{align*}
Indeed the $k$ matched coordinates contribute at most $k\log p$
bits. On the others it suffices to specify the restricted arrays
and one catalogue symbol per slot. This last cost allows for
information sent through the hidden part of the table. Since
$p>|\A|$, comparison proves the second assertion.
\end{proof}

\subsection{From the matching to the tests}
\begin{proof}[Proof of Proposition~\ref{prop:arrays}]
Discard matches across generators, which are always disagreements
by \eqref{eq:cat}. Within each generator class complete the remaining
partial bijection arbitrarily. Lemma~\ref{lem:rows} and \eqref{eq:match}
bound the expected number of disagreements after completion by
$O(\Delta)$. Average over $\xi$ to fix permutations $\pi_g$ of $[n]$
with
\[
           \E_T\sum_{g,i}\ind\{b_{g,i}\ne a_{g,\pi_g i}\}=O(\Delta).
\]
These permutations are now constants for the entire product law.
We do not condition either sender on the chosen auxiliary value.

For $w=w'g$ the entry at $w$ in table $i$ is the entry at $w'$ in
table $\pi_g i$ whenever that match holds. For $w=w'g^{-1}$ use the
match from $\pi_g^{-1}i$ to $i$ at the index $w'g^{-1}$, whose
product with $g$ reduces to $w'$. Thus any word of length at most
$L$ reads the centre entry at $wi$ except at $O(\Delta)$ starting
points in expectation. At each step the starting points are reindexed
by a permutation, so the counts add. Replacing each centre label by
the first sender's actual label costs at most $E$ further errors per
word in expectation. Every failed Boolean test on true labels is
therefore charged to a bad time or to one of these errors.

Fix a conditional equality of word images $ui=vi$. At starting
points with distinct endpoints use the first bit of the positive
tag of generator one at the two endpoints. The resulting edges,
with multiplicity, have maximum degree two since each word is a
permutation. Greedy edge colouring splits them into at most three
matchings. In each matching the sum of the two-bit entropy deficits
is at most $D_t$ by subadditivity. Two bits disagreeing with
probability below $1/4$ have entropy at most $1+h_2(1/4)<2$, by
encoding one bit and their difference. Hence at all but $O(D_t)$
of these starting points the disagreement probability is at least
$1/4$.

The event triggering the equality on the true labels is independent
of the centre tags. Thus the expected number of triggered false
equalities is bounded by $O(D_t)$ plus four times the expected
number detected by these two bits. A detection requires a bad time
or one of the propagation or label errors already counted. There
are only finitely many tests. The expected number of failed points
of the true assignment is $O(\Delta)$. Apply \eqref{eq:local} for
each realization of the first labels and average. The two counts
of rewards differ by at most $E$ in expectation. This proves
\eqref{eq:goal}.
\end{proof}

\section{The cost of deterministic interference}\label{sec:loss}

The additional symbols $W$ can carry the first message and can also
be correlated with all four arrays and the first labels. The selector
in \eqref{eq:outputs} limits how much of that correlation the cyclic
interference can reveal. We quantify both effects here.

\subsection{Accounting for the two receivers}
For a deterministic block code with independent uniform messages
$M_1,M_2$ let $\mathcal I=I(M_1;O_1)+I(M_2;O_2)$, in bits per
block. Define
\[
 L_W=n(1+b_0\log|G|),\qquad L_c=n\log(M+1)-\lambda F.
\]
At fixed $T$, the map $W\mapsto C_w$ has equal fibres and the mean
logarithm of its image size is $L_c$. Put
\begin{align*}
 D_*&=2m\log8+n\log b_0-H(t,s),&
 K_*&=\ell-H(Z_b\mid t,s),\\
 J_*&=\ell-H(X,V\mid W)+H(Z\mid W,T),&
 S_*&=I(W;Z\mid C,T),\\
 B_*&=L_W-L_c-H(W\mid C,T),&
 \delta&=D_*+K_*+J_*+S_*+B_* .
\end{align*}
Here $J_*\ge0$ by the field fibre bound conditional on $W$. Also
$B_*\ge E$, because $C_h$ identifies all bad times and fixes the
bit $h_i$ on each. For each fixed $(C,T)$ this reduces the number
of possible $W$ in the cyclic fibre by at least a factor two per bad
time. This argument allows the set of bad times to depend on $W$.
The other terms in $\delta$ are nonnegative as well.

The second output has entropy at most
$H(t,s)+H(Z_b\mid t,s)+\ell+n\log(3|G|)$. Given $M_2$, the table,
selector and all payloads are known. The remaining output entropy
is $H(Z,C\mid T)$, by independence of the senders. By the chain rule
\begin{align*}
 H(Z,C\mid T)
 &=H(Z,C\mid W,T)+I(W;C\mid T)+I(W;Z\mid C,T)\\
 &\ge H(Z\mid W,T)+H(W)-H(W\mid C,T)+S_* .
\end{align*}
Adding $H(W)+H(X,V\mid W)$ for receiver one cancels $H(W)$.
Substitution, using $\log|G|-\log(M+1)=\log M$, yields
\begin{equation}\label{eq:info}
                \mathcal I\le nQ+\lambda F-\delta .
\end{equation}

\subsection{What the selector can reveal}
Write $D_W=L_W-H(W)$ and $I_0=I(W;\X)$. For fixed $s$ let
$W_s=(w_{i,s_i})_{i=1}^n$. If $(W,V_0)$ is independent of $T$, then
\begin{equation}\label{eq:select}
 \E_s\big[n\log|G|-H(W_s\mid V_0)\big]
 \le \tfrac14\big(L_W-H(W\mid V_0)\big)+O(D_*\log|G|),
\end{equation}
where the entropy on the left is for each fixed selector word.
Indeed $n\log b_0-H(s)\le D_*$. At most $O(D_*)$ times have a
marginal selector atom exceeding $1/4$, by subadditivity and the
fixed entropy gap from the uniform law on $16$ symbols.

Order all the individual symbols of $W$, including the $h_i$.
Assign to each symbol the difference between the log size of its
alphabet and its entropy given $V_0$ and all preceding symbols.
These nonnegative differences sum to $L_W-H(W\mid V_0)$. For a
fixed subcollection its deficit is bounded by the sum of its
differences, since fewer symbols are conditioned on in its own
chain rule. Away from the exceptional times a symbol is selected
with probability at most $1/4$. At each exceptional time just one
symbol is selected and costs at most $\log|G|$. This proves
\eqref{eq:select}.

Let $B_w=L_W-L_c-H(W\mid C_w,T)\ge0$. We have
\[
 B_*=B_w+I(W;C_h\mid C_w,T),\qquad
 B_w=D_W-\big(L_c-H(C_w\mid T)\big).
\]
For each fixed $T$ the entropy deficit of $C_w$ on its image is
at most the deficit of $W_s$, by the equal fibre sizes of the map
from $W_s$. With $V_0$ constant, \eqref{eq:select} gives
\[
       \delta\ge B_w\ge \tfrac34 D_W-O(D_*\log|G|).
\]
In particular $D_W=O((1+\log M)\delta)$.

Put $I_Z=I(W;Z\mid T)$. Since $C_w$ is determined by $(W,T)$,
the chain rule followed by adding $C_h$ to the observation gives
\begin{align}
 I_Z&\le I(C_w;Z\mid T)+I(W;C_h\mid C_w,T)+S_*\nonumber\\
 &\le \E_s I(W_s;\X)+B_*+S_*\nonumber\\
 &\le \tfrac14(D_W+I_0)+O((1+\log M)\delta).
 \label{eq:IZ}
\end{align}
The middle inequality uses data processing at each fixed $T$ and
independence from the first input. The last uses \eqref{eq:select}
with $V_0=\X$. The selector may be correlated with every other
part of $T$.

Conversely the first two draws of Lemma~\ref{lem:couple} determine
$\X$ from the two \emph{full} mixtures up to one field symbol per
repeated slot. Since $D_t\le D_*$ we have
$H(\X)\le2H(Z\mid T)+O(D_*)$. Therefore
\begin{align*}
 I_0
 &\le 2H(Z\mid T)-H(X,V\mid W)+O(D_*)\\
 &=2I_Z+2J_*+H(X,V\mid W)-2\ell+O(D_*)\\
 &\le 2I_Z+O(\delta).
\end{align*}
Combining with \eqref{eq:IZ} leaves at most $I_0/2$ on the right,
whence $I_0+I_Z=O((1+\log M)\delta)$.

\subsection{Fixing the table}
\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
In \eqref{eq:arrayloss} we have $D_t\le D_*$, $K\le K_*$,
$E\le B_*$ and $J=J_*+I_Z-I(W;X,V)\le J_*+I_Z$.
Proposition~\ref{prop:arrays} gives, for a constant $c_0$ independent
of $n$ and $M$,
\[
       F\le nr+c_0(1+\log M)\delta.
\]
Choose and fix an integer $M\ge2$ with
$c_0(1+\log M)\log(1+1/M)<1$. Such an integer exists since the
left side tends to zero. Equation \eqref{eq:info} proves
$\mathcal I\le n(Q+\lambda r)$ for every block.

For a decoder with error probability at most $\epsilon$, conditioning
on its error indicator bounds the conditional message entropy by
$1+\epsilon\log|\mathcal M|$ for message set $\mathcal M$.
Consequently
\[
 (1-\epsilon)\log(|\mathcal M_1||\mathcal M_2|)
       \le n(Q+\lambda r)+2
\]
for joint average error at most $\epsilon$. Any independent random
seeds or agreed time sharing independent of the messages can be fixed
to a realization with no larger average error. Taking limits gives
the upper bound. The zero-error code of Section~\ref{sec:channel}
attains it in closure, also proving the full-rate assertion.
\end{proof}

\section{Finite actions and a sequence of tests}\label{sec:gap}

We turn to Proposition~\ref{prop:tests}. The first ingredient tests
one machine at a time. The second runs all those tests with the
same finite list of local instructions.

\begin{lemma}[Quantitative finite-action gap]\label{lem:gap}
Given a Turing machine, one can compute a finite list of words in
finitely many generators and a Boolean predicate on the bits
$\ind\{wx=x\}$ for those words, together with an integer
$\Lambda\ge1$. There is an absolute $c_1>0$ with the following
properties.
\begin{itemize}
\item If the machine halts, some action by permutations on a nonempty
finite set passes the predicate at every point.
\item If it does not halt, every action on a nonempty finite set
fails on at least a fraction $c_1\,2^{-10\Lambda}$ of its points.
\end{itemize}
The action is unrestricted, with inverse letters acting by actual
inverses.
\end{lemma}

\begin{proof}
We give the quantitative version of the conjunction argument in
Peng \cite[Lemma~2.1]{peng}. Use the tailored game of
\cite[Theorem~2.31]{bcv}. In the halting case it has a perfect
$Z$-aligned permutation strategy commuting along edges. In the
nonhalting case its synchronous quantum value is at most $1/2$.
These are precisely the completeness assumption and the value
convention in \cite[Definitions~6.5, 6.22, 6.24 and Theorem~7.3]{bclv}.
In particular no conclusion about arbitrary commuting-operator
strategies is needed.

Take the maximum answer length $\Lambda$ on the support, discarding
unused vertices. The game and the controlled linear constraints admit
finite expansion. Enumerate the bounded random computation tree
of the edge sampler and all readable answers at each sampled edge,
using the finite game encoding of \cite[\S2.5 and Remark~5.8]{bcv}.
Equivalently one can run all branches until they terminate. Follow
the format checks of \cite[Definition~2.45]{bcv}. For malformed
constraint data, impose the inconsistent row $1=0$ at that readable
assignment. If a supported question has malformed length, every
incident challenge rejects, so one may use the empty answer there
and impose the inconsistent row on those challenges.

Before applying the subgroup test, remove repeated questions as in
\cite[\S2.1]{two}. In \cite[p.~55]{bcv} a loop $xx$ has just one
answer, whereas Check~4 of \cite[Definition~7.1]{bclv} takes a product
over each endpoint. Replace $xx$ by an edge of the same probability
from $x$ to a fresh question $d_x$ with empty answer. Use the old
predicate on the single answer at $x$. In a two-slot description,
supply its readable bits to both slots and replace a parity equation
$u\cdot a+v\cdot b+j=0$ by $(u+v)\cdot a+j=0$ over $\mathbb F_2$.
This keeps the constant once. A row already indexed by the variables
of $x$ alone is left unchanged.

Indeed the projections for distinct answers to $x$ are orthogonal,
so only equal answers contribute on a loop. The only projection at
$d_x$ is the identity. Extending a strategy by it or deleting it
preserves the success probability. The empty question introduces
no observables, so the perfect aligned permutation strategy and
edge commutation are preserved as well. The maximum answer length
is unchanged.

If both answers always have length zero, evaluate all challenges
on the empty answers.
Use a constant predicate indicating whether all pass, and take
$\Lambda=1$ and a dummy generator. The two promises give the required
conclusion.

For positive maximum length, any empty answer can equivalently
be padded by one ignored bit. Give this bit the identity observable
in a perfect strategy and sum out the bit in an arbitrary strategy.
This preserves the maximum length. Form the associated subgroup test of
\cite[Definition~7.1]{bclv}. A finite permutation assignment and a
uniform point give a finitely described strategy by taking the
stabilizer of that point. Conversely such a strategy is represented
in this way. For each challenge the subgroup test asks for membership
of finitely many words in the stabilizer. This includes the words in
the constraints chosen after reading the initial bits, by expanding
over all possible answers. Membership means $wx=x$. Take the
conjunction of the challenge predicates over the entire positive
support. Perfect success in the halting case follows from
\cite[Theorem~7.3(1)]{bclv} since a perfect finite strategy passes each
positive challenge at every point.

If the conjunction fails on fraction $\alpha$, the subgroup test
accepts with probability at least $1-\alpha$. By
\cite[Theorem~7.3(2)]{bclv} the game then has a synchronous quantum
strategy of value at least $1-C\Lambda^4 2^{6\Lambda}\alpha$ for a
universal $C>0$. In the nonhalting case
\[
        \alpha\ge (2C\Lambda^4 2^{6\Lambda})^{-1}
             \ge (2C)^{-1}2^{-10\Lambda}.
\]
Decrease $c_1$ if needed for the zero-length case. This argument
needs neither a uniform positive gap independent of $\Lambda$ nor
the numerical value of $C$.
\end{proof}

\subsection{A fixed number of permutation generators}
Regard $D$ as a subset of the positive integers. For each $i\ge1$ apply
Lemma~\ref{lem:gap} to a machine that halts exactly when $i\in D$,
giving $\Lambda_i$ and a predicate. We first rewrite all predicates
using just three permutations, denoted $U_0,H_0,T_0$ in this section.

Every permutation is a product of two involutions, allowing the identity. On each cycle
in cyclic coordinates take $j\mapsto-j$ followed by $j\mapsto1-j$.
To realize $a$ involutions $p_1,\ldots,p_a$ simultaneously, use $a$
cyclic slots numbered from one, with two copies of the underlying
set in each. Add a dummy involution if needed. Let $U_0$ move to the
next slot, $H_0$ act as $p_j$ on the first copy in slot $j$ and
trivially on the second, and $T_0$ exchange copies only in slot one.
Set
\[
 H_j=U_0^{-(j-1)}H_0 U_0^{j-1},\quad
 W_j=H_j T_0 H_j^{-1}T_0^{-1},\quad
 w_j=\prod_{b=0}^{a-1} U_0^b W_j U_0^{-b}.
\]
The commutator $W_j$ acts as $p_j$ on both copies in the first slot
and fixes the rest. Thus $w_j$ acts as $p_j$ on every copy. Substitute
the two words for the factors of each original generator, in their
composition order. This preserves a perfect finite action by repetition.
For arbitrary $U_0,H_0,T_0$ the substituted words still give permutations,
which is all that soundness requires.

Convert each predicate to conjunctive normal form. Evaluate a clause
by clearing a flag, evaluating each literal, disjoining its value into
the flag, then checking the flag is one. A literal concerns a word in
the six directed table letters $U_0^{\pm1},H_0^{\pm1},T_0^{\pm1}$.
Reset a permutation accumulator to the identity, multiply on the
left by the letters in order from right to left, then read whether
the result fixes the current point. Apply the indicated negation
when updating the flag. An empty clause always fails, an empty
conjunction passes. No branch of this instruction list depends on
the answers.

\subsection{A schedule on a one-sided tape}
Use a single deterministic machine, with cells $0,1,\ldots$, that
computes and issues these lists successively. All commands are
delivered at cell zero, called the origin. A finite track there
records the phase while the head is away. Noncommand steps are idle
instructions. The verification interval for $i$ is
$[a_i,a_i+\ell_i)$, of length $\ell_i\ge\Lambda_i$, and contains the
whole instruction list with any necessary idle steps. It is followed
by a wait and then one output at time $r_i$. Arrange
\begin{equation}\label{eq:delay}
 r_i-a_i\ge100(\ell_i+i+1),\qquad r_{i+1}\ge r_i+2 .
\end{equation}
The verification and wait phases are called carry phases. There is
at least one transition outside these phases before each verification.

For clarity, a finite tape program can prepare the list on a work
track and transport each instruction to the origin, returning there
to end verification. It can pad with $\Lambda_i$ idle steps. To time
the wait, run the verification routine again from its prescribed
initial data on a separate track, suppressing its commands and
inserting a hundred idle steps per simulated step. Store a copy of
the index before starting, and add a delay of at least $100(i+1)$.
This repeats only the verification routine. Preparation, cleanup and
the control of the phase are ordinary finite tape operations. Hence
all the times in \eqref{eq:delay} are computable without deciding any
membership question.

Encode tape symbols, tracks and the head state, if present, in one
finite alphabet. A permanent marker at the origin distinguishes the
boundary. The true letter $c(u,v)$ at time $u$ and cell $v$ is given
by a fixed initial origin letter and blanks elsewhere, with update
rules
\begin{align*}
 c(u+1,0)&=\Phi_0(c(u,0),c(u,1)),\\
 c(u+1,v+1)&=\Phi(c(u,v),c(u,v+1),c(u,v+2)).
\end{align*}
Such rules follow by reading a head entering from a neighbouring
cell in the preceding configuration. Define them arbitrarily on
unused neighbourhoods. The origin letter specifies phase and command.
The flag, accumulator and answers to the commands are \emph{separate}
from this deterministic tape.

\section{Implementing the schedule by local tests}\label{sec:local}

Work on a nonempty finite set $\Omega$ with uniform measure $\mu$.
We specify a fixed alphabet of labels and a fixed list of permutations
and tests in the sense of Proposition~\ref{prop:tests}. It is useful
to build in two maps with controlled fibre sizes.

\subsection{Time and tape position}
Put $q=8$. The label contains a time digit $j(x)\in[q]$ and a space
digit in $[2]$, and bits for membership in sets $Z_0,B_0$. With
permutations $F_j$ define $fx=F_j x$ when the time digit is $j$.
Require for each $j$ that
\begin{equation}\label{eq:digit}
        j(x)=j\quad\Longleftrightarrow\quad F_j x\notin Z_0.
\end{equation}
Similarly define $h$ from the two space digits and two further
permutations, using $B_0$ instead of $Z_0$. When these requirements
hold everywhere, every point outside $Z_0$ has exactly $q$ preimages
under $f$ and all others have none. The analogous multiplicity for
$h$ is two. We arrange exactness below.

The local tests also require
\[
       fhx=hfx,\qquad \ind_{B_0}(fx)=\ind_{B_0}(x),\qquad
       \ind_{Z_0}(hx)=\ind_{Z_0}(x).
\]
Place a tape letter $c(x)$ at each point. At $x\in Z_0$ require the
initial letter for the origin if $x\in B_0$ and a blank otherwise.
Impose the updates
\[
 \begin{array}{ll}
 c(fx)=\Phi_0(c(x),c(hx))&\text{if }x\in B_0,\\
 c(fhx)=\Phi(c(x),c(hx),c(h^2x))&\text{for every }x.
 \end{array}
\]
Thus $B_0$ indicates the origin and $Z_0$ indicates initial time.
The letter is required to have the appropriate boundary marker.

The label has an activation bit. At every origin in a carry phase it
must agree at $x$ and $fx$. Require the reward bit to be one exactly
at active origin outputs. Activation acts as a proposed positive
answer to the membership question. The next tests control whether
such an answer can persist.

\subsection{Verification at an active origin}
In addition to the three table permutations use a permutation $V_0$
for the accumulator. Include in the label a clause flag, an assertion
bit and a colour from three colours. At every active origin verification
point $x$ with time digit $j$ impose the following.
\begin{enumerate}
\item For each directed table letter $G_0$ require $G_0x$ to have
the same origin status, activation, time digit and tape letter as $x$,
and require $G_0fx=fG_0x$.
\item On a reset require $V_0fx=fx$. On multiplication by $G_0$
require $V_0fx=F_jG_0 V_0x$. On all other steps require
$V_0fx=F_j V_0x$.
\item On a literal read, if the assertion bit is one require $V_0x=x$.
If it is zero require different colours at $x$ and $V_0x$. Update
the flag at $fx$ by disjoining the current flag with the assertion
bit, negated for a negative literal. On a clause start set the next
flag to zero. At the end check that the current flag is one. Preserve
the flag at every step other than a start or a literal read.
\end{enumerate}
No preservation by a table letter is required of the flag, colour
or assertion. The colour test lets an honest literal read certify
inequality. Colour every nontrivial cycle of the current permutation
properly with three colours. The two branches force the assertion
to be truthful whenever the tests hold.

All piecewise expressions in $f,h$ expand into finitely many cases on
digits at bounded word images. The prescription thus uses only Boolean
tests and equalities of words conditional on labels. In particular it
has fixed radius even though the words being evaluated by the machine
grow without bound.

\subsection{Repairing the fibre sizes}
Suppose a fraction $\alpha$ of points fail at least one test. Pass
to $q$ identical disjoint copies if necessary for divisibility.
Fractions are unchanged. Write $L_j$ for the time digit classes.
By \eqref{eq:digit}, $\mu(F_j L_j\mathbin{\triangle}Z_0^c)\le\alpha$.
Summing sizes gives $\mu(Z_0^c)=1/q+O(\alpha)$, and every $L_j$
has that size up to $O(\alpha)$. Move $O(\alpha)$ mass between
classes to make them equal and adjust $Z_0^c$ to size $|\Omega|/q$.
For each $j$ its new digit image and the new target differ on
$O(\alpha)$ mass and have equal size. Compose $F_j$ on the left
with the transpositions pairing their two differences. This makes
\eqref{eq:digit} exact. Do the same for $h$.

The changed labels and permutations cost $O(\alpha)$ in normalized
Hamming distance. Inverses change by the same fraction as the
permutations. A word of fixed length changes only at the union of
the preimages of the changed sets at its successive letters, and
the same holds for its label readings. Thus after repair the fraction
$\eps$ of failed points is $O(\alpha)$. The reward bit itself can
be left untouched. It suffices to prove the desired upper bound
assuming the fibre sizes exact.

\subsection{A failed computation has a local witness}
Let $\bad$ be the union of failure sets after repair. For $i\notin D$
write $\ell_i=l$ and let $D_i$ consist of points whose successive
images $f^t x$, $0\le t<l$, are active origins with tape letters
$c(a_i+t,0)$. We claim
\begin{equation}\label{eq:badindex}
          \mu(D_i)\le c_1^{-1}2^{10\Lambda_i}(7q)^{3l+2}\eps .
\end{equation}

Let $E_i$ consist of points from which $\bad$ can be reached by a
word of length at most $3l+1$ in $f$ and the six directed table
letters. Each letter has preimage multiplicity at most $q$, so
$\mu(E_i)\le (7q)^{3l+2}\eps$ by summing a geometric series.
For $x\in D_i\setminus E_i$ and every table word $w$ of length
at most $l$, we have
\[
 wx\in D_i,\qquad f^t wx=w f^t x\quad(0\le t\le l),
\]
with identical time digits along both trajectories for $t<l$.
Indeed, extend a word by one letter on the left. At each time before
$l$ on the preceding trajectory the preservation tests give the new
data and the commutation test advances the identity by one time
step. Each tested starting point is within the chosen radius.
This proves the assertions by induction, including the last
commutation at $t=l-1$.

Write $j_t=j(f^t x)$ and $F^{(t)}=F_{j_{t-1}}\cdots F_{j_0}$,
with $F^{(0)}$ the identity. Then $f^t wx=F^{(t)}wx$. After each
reset the accumulator obeys
\begin{equation}\label{eq:acc}
                  V_0 f^t x=F^{(t)}v x
\end{equation}
for the current accumulated word $v$. The reset gives this at the
next step with the empty word. Multiplication follows since
$G_0F^{(t)}v x=F^{(t)}G_0v x$, using the two trajectory identities
for $v$ and $G_0v$. These words have length at most $l$. Other steps
preserve \eqref{eq:acc} by the digit rule. At a read, invertibility
of $F^{(t)}$ shows that $V_0 f^t x=f^t x$ exactly when $v x=x$.
The flag updates therefore prove the whole predicate at $x$.

For each table generator restrict to pairs with both points in $D_i$
and extend this partial bijection to a permutation of $D_i$. Use its
inverse for inverse letters. From $x\in D_i\setminus E_i$ all paths
of length at most $l$ used in the predicate stay in $D_i$, so the
completed action agrees along every such path, also for inverse steps.
If $D_i$ is nonempty, the failure fraction in this finite action is
at most $\mu(E_i)/\mu(D_i)$. Lemma~\ref{lem:gap} proves
\eqref{eq:badindex}, which also holds when $D_i$ is empty.

\section{Counting rewards}\label{sec:count}
Define
\begin{equation}\label{eq:r}
 r=\frac{1-1/q}{2}\sum_{i\in D}q^{-r_i}.
\end{equation}
We prove Proposition~\ref{prop:tests} with this number.

\subsection{What a local error can cost}
For every $A_0\subseteq\Omega$ the exact time fibres give the identity
\begin{equation}\label{eq:renew}
      \mu(A_0)=\sum_{t\ge0}q^{-t}\mu(Z_0\cap f^{-t}A_0).
\end{equation}
Indeed the one-step formula is
$\mu(A_0)=\mu(Z_0\cap A_0)+q^{-1}\mu(f^{-1}A_0)$, and the
remainder on iteration tends to zero. Since $\mu(B_0)=1/2$ and
$\mu(f^{-1}B_0\mathbin{\triangle}B_0)\le\eps$, it also gives
\begin{equation}\label{eq:start}
  \big|\mu(Z_0\cap B_0)-(1-1/q)/2\big|\le\eps/q .
\end{equation}

For $x\in Z_0$ call the history to time $t$ faulty if
$h^v f^u x\in\bad$ for some $u,v\ge0$ with $u+v\le t$.
Let $A_t$ be the set of these starting points. Summing first over
the times influenced by each possible failure gives
\begin{align}
 \sum_{t\ge0} q^{-t}\mu(A_t)
 &\le \frac{1}{1-1/q}\sum_{v\ge0}q^{-v}
       \sum_{u\ge0}q^{-u}\mu(Z_0\cap f^{-u}h^{-v}\bad)\nonumber\\
 &=\frac{1}{1-1/q}\sum_{v\ge0}q^{-v}\mu(h^{-v}\bad)
 \le \frac{\eps}{(1-1/q)(1-2/q)} .
 \label{eq:triangle}
\end{align}
The equality uses \eqref{eq:renew} on each $h^{-v}\bad$. Bounding
each time preimage separately by $q^u\mu(h^{-v}\bad)$ would give a
divergent inner sum.

On a history without these faults the origin status persists. If
$x\in B_0$ then
\[
              c(h^v f^u x)=c(u,v)\qquad (u+v\le t).
\]
At time zero the whole initial row in the triangle is in $Z_0$ by
the preservation test along $h$. Points at positive distance cannot
be in $B_0$ by the range of $h$. For the induction use commutation at
the successive points to obtain
$fh^v f^u x=h^v f^{u+1}x$ where needed. The previous row contains
the neighbours for the interior update and cells zero and one for
the boundary update. This proves the claim by induction on $u$.

Apply \eqref{eq:renew} to the reward set. After charging faulty
histories by \eqref{eq:triangle}, every contribution starts in
$Z_0\cap B_0$ and occurs at an output time $r_i$. For $i\in D$ these
contributions total at most $r+O(\eps)$ by \eqref{eq:start} and
summability of the weights. For $i\notin D$, activation at the output
forces activation all the way back through the wait and verification.
Thus $f^{a_i}x\in D_i$. The corresponding contribution is at most
\[
 q^{-r_i}\mu(f^{-a_i}D_i)
 \le q^{-(r_i-a_i)}\mu(D_i)
 \le c_1^{-1}q^{-(r_i-a_i)}2^{10\Lambda_i}(7q)^{3\ell_i+2}\eps .
\]
Since $7q<2^6$, $\Lambda_i\le\ell_i$ and $q=8$, the coefficient of
$c_1^{-1}\eps$ is at most
$2^{-300(\ell_i+i+1)+28\ell_i+12}$ by \eqref{eq:delay}. The sum
over $i$ is finite. This proves the upper bound after repair. The
repair estimate gives \eqref{eq:local} on the original assignment.

\subsection{Finite assignments approaching the bound}
For $b\in\{q,2\}$ and horizon $H\ge3$, make ordinary levels
$0,\ldots,H-1$ of sizes $(b-1)b^{H-t}$ at level $t$, and a tail
of size $b$. The total is $b^{H+1}$. Split every level and the tail
into $b$ equal digit slices. For each digit map its slice of each
level $t<H-1$ bijectively to level $t+1$. Map its slices of the
last level and tail together bijectively to the tail, since their
sizes are $b-1$ and one. These partial maps extend to permutations,
each taking its digit set exactly onto the complement of level zero.

Take the product of the time and space constructions with one more
finite set of table coordinates. The time and space permutations
each change only their own factor. Use their level-zero sets for
$Z_0,B_0$. On ordinary levels use the true letters $c(u,v)$.
The boundary flags and commutations are exact. All errors in the
updates are confined to the last time level or tail and the last
two space levels or tail. Their combined measure tends to zero as
$H$ tends to infinity.

At the origin activate each interval from verification through output
for $i\in D$, and no others. Truncate at the horizon. This satisfies
the carry rule away from the tail boundary because each interval
has a preceding non-carry step. Choose a common finite table set
supporting perfect actions for the finitely many such verifications
meeting the horizon. Take the product of their witness sets and use
one factor per verification. At each ordinary active verification
level let the table letters act by the corresponding permutations
on that set, constant throughout the interval. Keep them the same
for the first following level, so commutation holds also on the last
verification transition. This is possible because of the wait.

At each such level use the prescribed accumulator permutation on
the table set, and its updated permutation on the next level. One
can start it at the identity. On an idle step $F_j$ advances the
time coordinate and preserves the table coordinate, as required
by the accumulator test. Set the literal assertions and flags to
their actual values at each table point. At each read choose the
three-colouring of the nontrivial cycles described above. All these
permutations act within the table factor at a fixed pair of time
and space coordinates and hence define global permutations. Complete
unused levels arbitrarily, setting the reward bit by its defining
rule. Failures still have measure tending to zero. Only existence
of the finite assignments is asserted. The finitely many correct
membership bits used to choose them need not be found effectively.

For ordinary output times $r_i<H$ with $i\in D$, the mass of the
active origin level is exactly $(1-1/q)q^{-r_i}/2$. The tail mass vanishes, so the reward fractions tend to~\eqref{eq:r}.

\subsection{The degree of the limit}
The times are computable, strictly increasing and separated by at
least two. In the sum in \eqref{eq:r}, after the term of index $i$
the remaining weight is at most $q^{-r_i}/(q^2-1)$, whether or not
$i\in D$. A membership oracle computes the sum by truncation.
Conversely, divide out the known prefactor and successively subtract
the already recovered terms. Approximate the remainder within
$q^{-r_i}/8$ and compare to $q^{-r_i}/2$ to decide membership of
$i$. This proves $\deg_T r=\deg_T D$ and completes the proof of
Proposition~\ref{prop:tests}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:transfer} to Proposition~\ref{prop:tests}.
The numbers $Q$ and $\lambda$ in \eqref{eq:Q} are computable for the
fixed integers defining the channel, with $\lambda>0$. The affine
formula \eqref{eq:value} and its inverse preserve the Turing degree.
Taking $D$ to be the halting set gives $\mathbf 0'$. Maximal error
is covered by the zero-error lower bound and the average-error upper
bound.
\end{proof}

\section{Consequences and a boundary case}\label{sec:scope}

\topic{The corner of the region}
The two-sided example in \cite[Theorem~1.1]{two} gives a curved
boundary arc. For the Z-interference channel here, a single point
maximizes every supporting functional in the following range.
For any computable weights $\beta_1\ge\beta_2>0$, the maximum of
$\beta_1 R_1+\beta_2 R_2$ on each of the three closed regions is
\[
             (\beta_1-\beta_2)C_1+\beta_2\capa .
\]
Indeed $R_1\le C_1$ by the output alphabet bound and
$R_1+R_2\le\capa$, with simultaneous equality in closure. For strict
inequality of the weights this forces the unique maximizing point
$(C_1,\capa-C_1)$. Its second coordinate and the support value both
have degree $\deg_T D$. Even if receiver one must get the full word
verbatim at each length, the supremal second rate is $\capa-C_1$.
Here the hidden part of the first encoding may be designed jointly
with the second code.

\begin{proposition}[Degree spectrum]\label{prop:spectrum}
Among finite deterministic Z-interference channels, the possible
Turing degrees of $\zero$ are exactly the computably enumerable
degrees, and the same holds for $\capa$. Every such degree occurs
for both quantities on the same channel.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:main} gives the realization assertion.
At each fixed length exhaustive enumeration gives the maximum product
of message sizes for zero error. Indeed the encoders are injective,
and all input words, codebooks and decoder tables are finite. Repetition
gives the supremum of the resulting normalized log products as $\zero$.
Thus $\zero$ is lower semicomputable.

For the average-error sum, let $A^n,B^n$ denote the two input words
and $O_1^n,O_2^n$ the output words. Then
\[
 \capa=\sup_{n\ge1}\ \sup_{P_{A^n}P_{B^n}}
      \frac{I(A^n;O_1^n)+I(B^n;O_2^n)}{n}.
\]
The error bound at the end of Section~\ref{sec:loss} gives the
converse by data processing. For achievability treat each input
word as one letter and apply the independent random coding argument
below to repetitions of this enlarged channel. The distribution
within each word need not factor. Rational laws are dense for each
$n$, and their information sums are computable. By continuity,
enumerating these laws and taking successively better rational lower
bounds proves lower semicomputability of $\capa$.

An irrational lower semicomputable real has the degree of its
computably enumerable strict lower cut in the rationals. An
approximation oracle decides each strict comparison by refinement,
and a cut oracle gives approximations by bisection. A rational real
has computable degree. This proves the other inclusion.
\end{proof}

\topic{Effective block lengths}
For a noncomputable
example, no computable function of $k$ can bound a length sufficient
to get within $2^{-k}$ of $\zero$. Taking the maximum up to that bound
and evaluating its logarithm to sufficient precision would compute
$\zero$. Exact attainment by a finite zero-error code is likewise
impossible for that example.

\topic{When the second receiver sees only the visible first input}
Suppose more generally that $O_1=f(a)=X$ and $O_2=g(X,b)=Y$ for a
finite deterministic channel. Then its ordinary average-error sum
capacity is the computable number
\begin{equation}\label{eq:special}
    \max_{P_X P_B}\big[H(Y)+H(X\mid Y,B)\big],\qquad X\in\im f ,
\end{equation}
where $B$ is the second input. This is the deterministic case of
Nair, Xia and Yazdanpanah \cite[Proposition~2]{nxy}, after replacing
the first input by $X$, interchanging users and taking weight
$\lambda=1$. In particular it includes every injective $f$.
We include a short proof to exhibit the effective bound.
For the converse use independence and determinism to
write the block information sum as
\begin{align*}
 H(X^n)+I(B^n;Y^n)
 &=H(Y^n)+H(X^n\mid Y^n,B^n)\\
 &\le\sum_{i=1}^n\big[H(Y_i)+H(X_i\mid Y_i,B_i)\big].
\end{align*}
Each term has a product input law. For the reverse bound choose one
representative for each $X$ and draw independent codebooks with the
two product distributions across time. For each link with input $L$
and output $O$, use the information density
$\log(P_{O\mid L}(O\mid L)/P_O(O))$ of its induced one-letter law.
The transmitted pair has independent repetitions of this law in the
ensemble. A wrong codeword is independent of the output, and under
that product law the exponential to base two of the block information
density has mean one. Thus the probability any wrong word exceeds
threshold $n(R+\eta)$ is at most $2^{-n\eta}$ for at most $2^{nR}$
messages. The true word exceeds it with probability tending to one
if $R+\eta<I(L;O)$, by the law of large numbers. Use a single message
when the mutual information is zero. A union bound and averaging give
deterministic codes approaching $H(X)$ and $I(B;Y)$ simultaneously.
Their sum is the objective in \eqref{eq:special}.

For computability, approximate the two input simplexes by rational
grids. Total variation error in the joint law is at most the sum of
the two input errors, also after taking images and marginals. For
two laws on $a$ symbols at distance $u$, couple them to agree with
probability $1-u$ by using their common masses. Conditioning on the
disagreement indicator bounds the entropy difference by
$h_2(u)+u\log a$. This gives an effective modulus for each entropy
in \eqref{eq:special}, writing conditional entropy as a difference.
The hidden first input choices affecting receiver two in
\eqref{eq:outputs} are therefore essential to the example.

\appendix
\section{An alternative finite-action gap}\label{app:gap}

This appendix gives an independent way to obtain the input of
Lemma~\ref{lem:gap}, using Fu, Yu, Zhang and Zhao
\cite[Theorem~1]{fu} in place of \cite{bclv,bcv}. In this version
one may take $\Lambda=1$. The resulting schedule and channel can
differ from those above.

The external theorem produces a finite system of sign equations,
each involving three distinct variables. On halting there are
self-adjoint unitaries in a common nonzero finite dimension that
commute within each equation and have the prescribed products.
On nonhalting the entangled value of the following game is at most
$0.9135$. Alice receives a uniformly random equation and must give a
satisfying triple of signs. Bob receives just one of its variables,
chosen uniformly, and must give the same sign. This is the game
specified in \cite[pp.~3--4]{fu}. An empty system, if allowed, may
be treated as a constant success.

Use permutations for every variable and one additional symbol $J$.
Test that they square to the identity, that $J$ commutes with them
all, and that $J$ fixes no point. For an equation with right hand side
$(-1)^b$ require $XYZ=J^b$ in all six orders. Each equality of words
is a fixed-point predicate after multiplication by an inverse.
Conjoin all tests.

\subsection{Exact solutions}
On halting set $J=-I$ in the operator solution. We explain why the
resulting matrix identities can be preserved in a finite group.
The finitely many entries generate a field $K$ over $\mathbb Q$.
Take a maximal algebraically independent subset $t_1,\ldots,t_a$
of these generators. Then $K$ is a finite extension of
$\mathbb Q(t_1,\ldots,t_a)$, since each remaining generator is
algebraic. Regard the matrices as linear maps over this smaller
field by choosing a basis of the extension. They still square to the
identity and $J$ is still minus the identity.

Clearing denominators puts all entries in $\Z[t_1,\ldots,t_a,1/P]$ for a nonzero integer
polynomial $P$. Specialize the variables to integers avoiding its
zeros and reduce modulo an odd prime not dividing the resulting
integer. All product identities persist, and the generators are
invertible by their square identities. In the finite image $J$ is nonidentity.
The regular action therefore passes every test at every point.

\subsection{Approximate permutations give a strategy}
Let $\rho=10^{-10}$. Suppose the conjunction fails on at most a
fraction $\rho$ of a finite set of size $N$. Replace each permutation
on cycles of length greater than two by the identity there. This
changes at most $\rho N$ points per permutation by the square tests.
Use the resulting real symmetric permutation matrices $A_j,J$.
Write $\|L\|_2^2=\operatorname{Tr}(L^*L)/N$ and $S=(I-J)/2$. Then
$S$ is a projection with $\|S\|_2^2\ge(1-2\rho)/2$ by the original
test for fixed points of $J$ and the change to $J$.

Two permutation matrices at normalized Hamming distance $\eta$ have
squared distance $2\eta$ in this norm. A product changes in Hamming
distance by at most the sum of the factor changes. Thus the commutation
and ordered equation tests, each with at most four factor changes
across the two sides, give
\begin{equation}\label{eq:refl}
 \|[A_j,S]\|_2\le2\sqrt\rho,\qquad
 \|(A_X A_Y A_Z-(-1)^bI)S\|_2\le4\sqrt\rho .
\end{equation}
For the first bound divide $\sqrt{10\rho}$ by two. For the second
use $J^b S=(-1)^b S$ and the operator norm bound on $S$. Comparing
the orders $ZXY$ and $ZYX$ and multiplying on the left by $A_Z$
gives $\|[A_X,A_Y]S\|_2\le8\sqrt\rho$.

Use the unit vector proportional to
$\sum_{a,b'}S_{a b'}\,e_a\otimes e_{b'}$. Bob measures $A_j^\mathsf T$.
Alice measures $A_X$ and then $A_Y$, with projections
$P_x=(I+x A_X)/2$, $Q_y=(I+y A_Y)/2$, and reports
$x,y,(-1)^bxy$. The operators $Q_yP_x$ form the successive
measurement with $\sum_{x,y}P_x Q_y P_x=I$.
For Alice's reported sign $c=c(x,y)$ on variable $j$, the mismatch
probability conditional on the questions is
\[
       \frac{1}{4\|S\|_2^2}\sum_{x,y=\pm1}
            \|Q_y P_x(SA_j-cS)\|_2^2.
\]
Indeed Bob's opposite outcome multiplies the matrix $S$ on the right
by $(I-cA_j)/2$.

In each summand first commute $A_j$ through $S$ at cost
$2\sqrt\rho$ in norm. For $j=X$ the remainder vanishes. For $j=Y$
move $A_Y$ through $P_x$ on $S$ at cost at most $4\sqrt\rho$,
and use $Q_yA_Y=yQ_y$. For $j=Z$, the order $YXZ$ in
\eqref{eq:refl} gives
$\|A_Z S-(-1)^b A_X A_Y S\|_2\le4\sqrt\rho$ after left multiplication
by $A_X A_Y$. Use $P_x A_X=xP_x$ and the same commutation with
$P_x$ as before. Thus every norm is at most $10\sqrt\rho$. The
loss is at most $100\rho/\|S\|_2^2<0.0865$, contradicting the
nonhalting bound. This proves the alternative gap.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{9}
\setlength{\itemsep}{4pt}\setlength{\parskip}{0pt}
\bibitem{two}
\href{https://github.com/devinokeefe/information-theory/tree/1849ec7508a989718b519b86c4e921453d98048c/papers/interference-channel}{\emph{A two-user interference channel with noncomputable capacity}}.
Preprint, 15 December 2026. GitHub, \texttt{devinokeefe/information-theory},
revision \texttt{1849ec7}.

\bibitem{multi}
\href{https://github.com/anadim/information-theory/tree/afdd40a1ec3bff310383716546e023a02926839b/multi-user-channels}{\emph{Multi-User Information Theory Is Uncomputable}}.
GitHub, \texttt{anadim/information-theory}, revision \texttt{afdd40a}.

\bibitem{bclv}
L.~Bowen, M.~Chapman, A.~Lubotzky and T.~Vidick.
\emph{The Aldous--Lyons conjecture I: Subgroup tests}.
\href{https://arxiv.org/abs/2408.00110v1}{arXiv:2408.00110v1}.

\bibitem{bcv}
L.~Bowen, M.~Chapman and T.~Vidick.
\emph{The Aldous--Lyons conjecture II: Undecidability}.
\href{https://arxiv.org/abs/2501.00173v1}{arXiv:2501.00173v1}.

\bibitem{fu}
H.~Fu, N.~Yu, X.~Zhang and T.~Zhao.
\emph{$\mathrm{LIN\text{-}MIP}^*=\mathrm{RE}$}.
\href{https://arxiv.org/abs/2612.47621v1}{arXiv:2612.47621v1}.

\bibitem{ggmt}
W.~T.~Gowers, B.~Green, F.~Manners and T.~Tao.
\emph{Marton's conjecture in abelian groups with bounded torsion}.
\href{https://arxiv.org/abs/2404.02244v2}{arXiv:2404.02244v2}.

\bibitem{nxy}
C.~Nair, L.~Xia and M.~Yazdanpanah.
\emph{Sub-optimality of the Han--Kobayashi achievable region for
interference channels}.
\href{https://arxiv.org/abs/1502.02589v1}{arXiv:1502.02589v1}.

\bibitem{peng}
X.~Peng. \emph{Noncomputability of capacity in classical multiuser
channels}. \href{https://hexagonmath.org/pdf/2612.02428v1}{Hexagon preprint 2612.02428v1}.

\bibitem{xiao}
M.~Xiao. \emph{The uncomputability of quantum capacity}.
\href{https://arxiv.org/abs/2612.19998v1}{arXiv:2612.19998v1}.
\end{thebibliography}
\end{document}